\documentclass[11pt]{amsart}

\usepackage{amsmath, amssymb, amscd, mathrsfs, url, pinlabel,setspace,hyperref,verbatim}
\usepackage[margin=1.25in,marginparwidth=1in,centering,letterpaper,dvips]{geometry}
\usepackage{color,dcpic,latexsym,graphicx,epstopdf,comment}
\usepackage[all]{xy}
\usepackage{tikz,pgfplots}
\usepackage{tikz-cd,circuitikz}
\usepackage{enumitem,upquote,tabularx,textcomp,setspace,color}
\usepackage{makecell}
\usepackage{caption} 

\usepackage{todonotes}
\pgfplotsset{compat=1.18}

\newtheorem {theorem}{Theorem}

\newtheorem {lemma}[theorem]{Lemma}

\newtheorem {corollary}[theorem]{Corollary}

\numberwithin{equation}{section}
\numberwithin{theorem}{section}

\theoremstyle{definition}
\newtheorem{definition}[theorem]{Definition}

\newcommand{\SFH}{\mathit{SFH}}
\newcommand{\HF}{\widehat{\mathit{HF}}}
\newcommand{\HFK}{\widehat{\mathit{HFK}}}
\newcommand{\SHI}{\mathit{SHI}}
\newcommand{\KHI}{\mathit{KHI}}
\newcommand{\Z}{\mathbb{Z}}
\newcommand{\C}{\mathbb{C}}

\title{Sutured instanton homology is isomorphic to sutured Heegaard Floer homology}

\author{John A. Baldwin}
\address{Department of Mathematics \\Boston College}
\email{john.baldwin@bc.edu}

\author{Zhenkun Li}
\address{Academy of Mathematics and Systems Science\\Chinese Academy of Sciences}
\email{zhenkun@amss.ac.cn}

\author{Steven Sivek}
\address{Department of Mathematics\\Imperial College London}
\email{s.sivek@imperial.ac.uk}

\author{Fan Ye}
\address{School of Mathematical Sciences\\Peking University}
\email{flyye@math.pku.edu.cn}

\makeatletter

\begin{document}

\begin{abstract}
For any balanced sutured manifold $(M,\gamma)$ with $H_2(M;\Z) = 0$, we show that $\SFH(M,\gamma) \cong \SHI(M,\gamma)$ with coefficients in $\C$. This follows from the foundational work in our  manuscript \cite{blsy2026spectral}, together with a recent AI-generated result which shows that a version of our spectral sequence relating knot Floer homology and instanton knot homology collapses, giving  an isomorphism  $\HFK(S^3,K)\cong \KHI(S^3,K)$  for any knot $K\subset S^3$. 
\end{abstract}

\maketitle

\section{Introduction}
The main result of this article is the following theorem relating sutured Heegaard Floer homology \cite{juhasz2006holomorphic} to sutured instanton Floer homology \cite{kronheimer2010knots}.

\begin{theorem} \label{main isomorphism}
    Let $(M,\gamma)$ be a balanced sutured manifold with $H_2(M;\Z)=0$.  Then $\SFH(M,\gamma; \C) \cong \SHI(M,\gamma; \C)$.
\end{theorem}

As a corollary we obtain an isomorphism between Heegaard Floer homology and framed instanton homology for  rational homology 3-spheres.

\begin{corollary} \label{cor}
    If $Y$ is a rational homology 3-sphere then $\HF(Y;\C) \cong I^\#(Y;\C).$
\end{corollary}
\begin{proof}
The Heegaard Floer and framed instanton invariants of a closed 3-manifold $Y$ are isomorphic to the respective sutured invariants of the sutured manifold obtained by removing a 3-ball from $Y$ and decorating the newly formed 2-sphere boundary with a  connected suture. If $Y$ is a rational homology 3-sphere, then this sutured manifold satisfies the hypothesis on second homology in Theorem \ref{main isomorphism}, and the corollary follows.
\end{proof}

Recall that a rational homology 3-sphere $Y$ is called a \emph{Heegaard Floer L-space} if \[\dim_\C \HF(Y;\C) = |H_1(Y;\Z)|,\] and an \emph{instanton L-space} if \[\dim_\C I^\#(Y;\C) = |H_1(Y;\Z)|.\]
Corollary \ref{cor} therefore implies that a Heegaard Floer L-space is also an instanton L-space, and vice versa.  A 3-manifold $Y$ is said to be \emph{$\mathrm{SU}(2)$-abelian} if every homomorphism \[\rho:\pi_1(Y) \to \mathrm{SU}(2)\] has abelian image. Baldwin--Sivek proved  \cite{BS18} that an $\mathrm{SU}(2)$-abelian rational homology 3-sphere $Y$ is an instanton L-space so long as its fundamental group is \emph{cyclically finite}. This technical condition automatically holds, for example, if $H_1(Y)$ is trivial or is cyclic of prime power order. Hence, we have the following corollary (wholly independent of the resolution of the Poincar{\'e} conjecture), which we do not know how to prove in any other way.

\begin{corollary} \label{cor: su2-abelian}
    An $\mathrm{SU}(2)$-abelian rational homology 3-sphere with cyclically finite fundamental group is a Heegaard Floer L-space.
\end{corollary}

\noindent{\bf Human declaration.} This note was  written entirely by hand. It depends for the most part on our recent  foundational manuscript \cite{blsy2026spectral}, where among other things we establish a spectral sequence from knot Floer homology to instanton knot homology, together with our previous work  on structural aspects of sutured instanton homology. We are posting on Hexagon because the final argument also relies on an AI-generated result elicited by someone else, which shows that our spectral sequence collapses, and hence   that $\HFK \cong \KHI$ for any knot $K\subset S^3$, and we do not believe that anyone has understood or verified that result. 

\section{Any sutured handlebody appears in the guts of a knot}

Throughout this paper, we will work with coefficients in $\C$ unless stated otherwise. Recent AI-generated work \cite{2} claimed the following.
\begin{theorem}[{\cite[Theorem 1.3]{2} and \cite[Theorem 1.6]{blsy2026spectral}}]\label{thm: HFK-hat = KHI}
	For any knot $K\subset S^3$, and any Alexander grading $i\in\Z$, we have
	\[
		\HFK(S^3,K,i)\cong \KHI(S^3,K,i).
	\]
\end{theorem}
In fact, we will only require the case $i=g(K)$ of Theorem~\ref{thm: HFK-hat = KHI}.

\begin{lemma}\label{lem: SFH = SHI for sutured handlebody}
	For any balanced sutured handlebody $(M,\gamma)$, we have 
	\[
		\mathit{SFH}(M,\gamma) \cong \mathit{SHI}(M,\gamma).
	\]
\end{lemma}
\begin{proof}
	Since $M$ is a handlebody, it embeds into $S^3$. We fix such an embedding and work on $N = S^3 - {\rm int}(M)$. The suture $\gamma$ is also on $\partial N$. We take a not necessarily tight contact structure $\xi$ on $(N,\gamma)$, such that $\partial N$ is convex and $\gamma$ is the dividing curve, which always exists, e.g., by \cite{giroux1991convexite}. Then we take the partial open book decomposition of $\xi$, as in \cite{bs2016instanton}. This gives a construction of $(N,\gamma)$ from a product sutured manifold $(S\times [-1,1],\partial S)$ by attaching a set of contact $2$-handles $c_1,\cdots,c_n$. We may further assume by stabilizing the partial open book that $\partial S$ is connected. Each contact $2$-handle $c_i$ can be viewed dually as a contact $1$-handle $c_i^{\dagger}$ glued to $(M,\gamma)$. Let
	\[
		(M',\gamma') = (M,\gamma)\cup c_1^{\dagger}\cup\cdots\cup c_n^{\dagger}.
	\]
	We know as in \cite[Section 3.2]{bs2016instanton} and \cite[Section 3.3.2]{juhasz2020contact} that gluing contact 1-handles does not change either sutured invariant, so
	\[
		\SHI(M',\gamma') \cong \SHI(M,\gamma)\text{ and }\SFH(M',\gamma') \cong \SFH(M,\gamma).
	\]

Since $S$ has connected boundary, $(M',\gamma')$ is indeed the Seifert surface complement of a knot $K\subset S^3$ with Seifert surface $S$.  Hence by \cite[Proposition 7.11 and proof of Proposition 7.16]{kronheimer2010knots} and \cite[Theorem~1.5]{juhasz2008decomposition},
%\todo{are these the right citations?}
we know that
	\[
		\mathit{SHI}(M',\gamma') \cong \mathit{SHI}(S^3,K,g(S))\cong \widehat{\mathit{HFK}}(S^3,K,g(S)) \cong \SFH(M',\gamma')
	\]
%\todo{changed $\SFH(M,\gamma)$ to $\SFH(M',\gamma')$}%
and we are done.
\end{proof}

\section{Induction on the tunnel number of a balanced sutured manifold}
\begin{definition}\label{defn: tunnel number}
	Suppose $M$ is a connected compact oriented $3$-manifold with boundary $\partial M \neq \emptyset$. Define its {\it tunnel number} $t(M) \geq 0$ to be the minimal number of components of a tangle $(T,\partial{T})\subset (M,\partial M)$, such that $M - N(T)$ is a handlebody. It is a classical result that any such $M$ has a finite tunnel number.
\end{definition}

\begin{theorem}\label{thm: main}
	For any balanced sutured manifold $(M,\gamma)$ with $H_2(M;\Z) = 0$, we have 
	\[
		\SFH(M,\gamma) \cong \SHI(M,\gamma).
	\]
\end{theorem}
\begin{proof}
We perform induction on $t(M)$, as defined in Definition \ref{defn: tunnel number}. The base case $t(M) = 0$ implies that $M$ is a handlebody, so Lemma \ref{lem: SFH = SHI for sutured handlebody} applies.

Assume now that $M$ has tunnel number $k \geq 1$, and that the theorem holds for any sutured manifold with tunnel number $k - 1$.  By definition, there exists a connected tangle $(T,\partial T)\subset (M,\partial M)$, such that $t(N) = k - 1$ where $N = M - {\rm int}(N(T))$.  As in \cite[Section 3.1 and Figure 3]{blsy2026spectral}, we construct sutures $\Gamma_n$ on $N$ as follows: first, we can arrange $T$ so that $T\cap R_{\pm}(\gamma) \neq \emptyset$. Take a meridian $\mu$ of $T$, properly oriented so that $(N,\gamma\cup\mu)$ is a balanced sutured manifold. Take two arcs connecting $\gamma$ and $\mu$, one on $R_+(\gamma\cup\mu)$ and one on $R_-(\gamma\cup\mu)$. Then we take a band sum of $\gamma$ and $\mu$ along the two arcs, and twist the resulting suture along $\mu$ enough times to obtain $\Gamma_n$.

Letting $\mu'$ be a push-off of $\mu$ into the interior of $N$, the surgery exact triangle along $\mu'$ yields the following exact triangle: 
\[
	\xymatrix{
		\mathit{SHI}(-N, -\Gamma_n) \ar[rr] && \mathit{SHI}(-N, -\Gamma_{n+1}) \ar[dl]^{F}\\
		&\mathit{SHI}(-M,-\gamma)\ar[ul]&
	}	
\]
See also \cite[Proposition 4.29]{wang2022cosmetic} or \cite[Equation (3.5)]{blsy2026spectral}.
As in \cite[Lemma~3.22]{liye2022heegaard}, when $n$ is large enough, the map $F$ is surjective. A similar argument shows that its Heegaard Floer analogue is also surjective. As a result, we conclude that
\begin{align*}
		\dim_{\C} \SHI(M,\gamma) &= \dim_{\C} \SHI(-M, - \gamma)\\
		&=  \dim_{\C}\SHI(-N, - \Gamma_{n+1}) - \dim_{\C}\SHI(-N, - \Gamma_{n})\\
		&= \dim_{\C}\SFH(-N, - \Gamma_{n+1}) - \dim_{\C}\SHI(-N, - \Gamma_{n})\\
		&= \dim_{\C} \SFH(-M, - \gamma)\\
		&= \dim_{\C} \SFH(M,\gamma).
\end{align*}
Here the transition from $\SHI$ to $\SFH$ follows from the inductive hypothesis. The fact that $\dim_{\C} \SHI(M,\gamma) = \dim_{\C} \SHI(-M, -\gamma)$ follows from the duality of instanton Floer homology under orientation reversal and the fact that the $\mu(R)$ operators used to define $\SHI$ have isomorphic generalized $\lambda$- and $-\lambda$-eigenspaces for all $\lambda$. Similarly, the equality $\dim_{\C} \SFH(-M, - \gamma)= \dim_{\C} \SFH(M,\gamma)$ follows from duality and spin${}^c$ conjugation in Heegaard Floer homology. This completes the proof.
\end{proof}

\end{document}